\documentclass[12pt]{article}
\usepackage[letterpaper,textwidth=5.84in,textheight=8.12in,top=1.38in,headheight=16pt,headsep=22pt,footskip=32pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{HTML}{18314B}
\definecolor{accent}{HTML}{6A467B}
\usepackage[linkcolor=accent,citecolor=accent,urlcolor=accent,colorlinks=true]{hyperref}
\hypersetup{pdftitle={Collisions of block profiles},pdfauthor={Jaden Wong},pdfsubject={How many subset counts distinguish integer partitions?}}
\newtheorem{thm}{Theorem}[section]

\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}

\newcommand{\lead}[1]{\par\medskip\noindent\textcolor{accent}{\textbf{#1}}\enspace}

\newcommand{\floor}[1]{\left\lfloor#1\right\rfloor}

\renewcommand{\arraystretch}{1.1}
\selectfont
\begin{document}
\thispagestyle{plain}
\noindent{\color{accent}\small\scshape Enumerative combinatorics}\par
\vspace{.8em}
\noindent{\color{ink}\huge\bfseries Collisions of block profiles\par}
\vspace{.55em}
\noindent{\Large How many subset counts distinguish integer partitions?\par}
\vspace{.9em}
\noindent Contributed by Jaden Wong \hfill {\small MSC 2020 \enspace 05A17}\par
\vspace{.6em}
{\color{accent}\hrule height 1pt}

\begin{abstract}
A partition of a finite population into $k$ blocks is observed through counts of subsets contained in one block. We ask for the smallest order of observation that always determines the multiset of block sizes. At fixed excess $u=n-k\ge6$ the number of indistinguishable pairs at order two stabilizes exactly at $k=u-2$. All higher collision counts stabilize by the same point. With six blocks the minimum sufficient order rises from four to five at population size 36 and returns to four at 37. We give explicit witnesses, general bounds and exact collision tables.
\end{abstract}
\section{A counting form of reconstruction}
For a partition of $n$ objects into $k$ nonempty blocks let $a_1\le\cdots\le a_k$ be the sizes. We call this list the profile. A query of order $j\ge1$ counts the $j$-element subsets lying entirely within a block. Since a nonempty subset cannot be in two disjoint blocks, the answer is
\[
 M_j(a)=\sum_{i=1}^k\binom{a_i}{j}.
\]
Assume that $k$ and $n$ are given. Set $M_0=k$ by convention. The observations concern sizes alone and cannot identify the members of a block.

Let $C_d(n,k)$ count unordered pairs of different profiles agreeing on $M_1,\ldots,M_d$. Write $D(n,k)$ for the smallest $d\ge1$ with $C_d(n,k)=0$. Thus $D=1$ when the profile is already unique. At $n=12,k=3$ the lists $(2,5,5)$ and $(3,3,6)$ both give 21 pairs in common blocks. The corresponding counts of triples are 20 and 22. Neither knowing the total nor counting the pairs resolves the ambiguity.

Equality of the first $d$ counts, with $k$ fixed, is equivalent to equality of the ordinary power sums through degree $d$. Indeed the polynomials $\binom{x}{j}$ for $0\le j\le d$ form a triangular basis with leading coefficients $1/j!$. This links collisions to the equal powers problem of Prouhet, Tarry and Escott, discussed for example by Nguyen \cite{nguyen}. We impose both a population total and a block count and allow repeated sizes.

\section{Two bounds on the observation order}
\begin{prop}
For all feasible parameters $D(n,k)\le k$. A collision at order $d$ requires
\[
  2(n-k)\ge\binom{d+2}{2}.
\]
\end{prop}
\begin{proof}
Write $p_j=\sum_i a_i^j$ and $E(z)=\prod_i(1+a_i z)$. Logarithmic differentiation as a formal series gives
\[
 E'(z)=E(z)\sum_{j\ge1}(-1)^{j-1}p_j z^{j-1}.
\]
Knowing $p_1,\ldots,p_k$ and the constant coefficient one recovers each coefficient of $E$ by comparing powers in order. Its factors recover the profile with multiplicity.

For the other assertion subtract the two multiplicity functions on positive sizes, discard their zeros and list the remaining sizes in increasing order. The signed differences must change sign at least $d+1$ times. Otherwise place a real root strictly between successive sizes wherever the sign changes. The product of the associated linear factors, after choice of overall sign, has the same sign as the difference at every retained size. Its sum against the differences is strictly positive, contradicting equality on all polynomials of degree at most $d$.

Thus at least $d+2$ distinct positive sizes occur across the two profiles. Each size $b$ contributes at least $b-1$ to the pooled excess above one per block. The smallest possible sum of these contributions is $0+1+\cdots+(d+1)$.
\end{proof}
The argument also applies after cancelling matching blocks. In particular any proposed witness can be reduced to disjoint supports before checking the bound on its excess. The degree bound handles small numbers of blocks, while the second bound can be much stronger when most blocks are singletons.

\section{Stabilization along a diagonal}
Hold $u=n-k$ fixed. Subtract one from each size and discard zero entries. This identifies profiles with partitions of $u$ into at most $k$ positive parts. Conversely pad such a partition with zeros and add one throughout. Agreement through degree $d$ is equivalent to agreement of the positive power sums of the excess parts through degree $d$, because translation by one preserves polynomial degree and the padded lists have equal length.

As $k$ increases, previously available collisions persist by adding a singleton to both profiles. New collisions can occur only when a partition of greater length becomes available.
\begin{thm}
For $u\ge6$ and every $d\ge2$, the counts $C_d(k+u,k)$ are constant for $k\ge u-2$. For $d=2$ the increase from $k=u-3$ to $k=u-2$ is strict.
\end{thm}
\begin{proof}
Write $b_i$ for the positive excess parts and consider
\[
 T=\sum_i\binom{b_i}{2}=M_2-u.
\]
Only the all-ones partition has $T=0$. Only one two with all remaining parts one gives $T=1$. These are exactly the partitions of lengths $u$ and $u-1$. Neither can enter a collision at order two or higher. Thus at length bound $u-2$ every possible collision is present.

For sharpness take one three and $u-3$ ones on one side and three twos and $u-6$ ones on the other. Both have total $u$ and $T=3$. Their lengths are $u-2$ and $u-3$. The pair first appears at the claimed step and no previous pair disappears.
\end{proof}

A further consequence is an exact count of the new pairs at this last step. The only other excess partition of length $u-2$ has two twos and all remaining parts one. Its $T=2$ is unique since any part of size at least three already contributes three. At $T=3$ the two possibilities in the proof exhaust the list. Hence the last increase at order two is exactly one. It disappears at order three since the excess counts $\sum_i\binom{b_i}{3}$ are respectively one and zero. Thus $k=u-3$ already suffices for stabilization at every order $d\ge3$.

\section{An isolated increase with six blocks}
Along a fixed value of $k$ we cannot add a singleton freely. One operation still available is to add one to all entries. This takes $n$ to $n+k$ and preserves the first order of disagreement by the triangular translation rule. In particular $D(n+k,k)\ge D(n,k)$, but the same conclusion need not hold for a unit increase of $n$.

At $k=6$ consider the profiles
\[
 (1,5,5,5,10,10),\qquad (2,2,7,7,7,11).
\]
Their difference of size generating polynomials is
\[
 z-2z^2+3z^5-3z^7+2z^{10}-z^{11}.
\]
Substitution of $1+x$ for $z$ gives the differences of subset counts as coefficients. The coefficients through degree four vanish and the coefficient at degree five is $507-525=-18$. Thus order five is necessary at $n=36$. The finite enumeration below gives the following local comparison.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$n$&profiles&$C_3$&$C_4$&$D$\\
\midrule
35&1057&41&0&4\\
36&1206&61&1&5\\
37&1360&58&0&4\\
\bottomrule
\end{tabular}
\end{center}
At 36 the displayed pair is the only one surviving order four, and its separation at order five proves sufficiency there. The zero entries at 35 and 37 are exhaustive computational results, so the enumeration procedure is part of the argument.

\section{How to reproduce the finite claims}
Generate nondecreasing lists recursively. With remaining total $s$, remaining length $b$ and lower bound $a$, try each first entry $x$ from $a$ through $\floor{s/b}$, then recurse with $(s-x,b-1,x)$. At length one emit the remaining total if it meets the bound. The average bounds the first entry and each branch fixes it uniquely. Induction therefore gives every profile exactly once.

Initially all profiles form one class. At stage $j$ subdivide each surviving class by the integer $M_j$. A subclass of size $v$ contributes $\binom v2$ pairs. Discard singleton subclasses because later subdivision cannot create a pair in them. Stop at the first empty stage or at $k$, where the polynomial argument guarantees termination. For $P$ profiles this uses at most $O(k^2P)$ evaluations of individual binomial terms, apart from generating the lists. No comparison over all $P(P-1)/2$ pairs is necessary.

The tables cover each $12\le n\le38$ and $3\le k\le10$. Each witness at the foot of a table attains the largest required order in that table. The program checks the witness independently with ordinary powers. Through $n=15$ it also compares the profile generator with all ordered compositions obtained by placing cuts among $n$ units and sorting the lengths.

Lean 4.19.0 checked cancellation, preservation of a difference upon common addition and a signed difference identity twice. The sign argument, stabilization theorem and census are outside Lean. OpenAI Codex generated the paper and code under the direction of contributor Jaden Wong. No human review is claimed.

\clearpage\subsection*{3 blocks}
The three middle counts refer to unordered pairs of different profiles still indistinguishable after the indicated subset orders. The last column is the minimum sufficient order.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$n$&profiles&$C_2$&$C_3$&$C_4$&$D$\\\midrule
12&12&2&0&0&3\\
13&14&0&0&0&2\\
14&16&0&0&0&2\\
15&19&4&0&0&3\\
16&21&1&0&0&3\\
17&24&1&0&0&3\\
18&27&6&0&0&3\\
19&30&1&0&0&3\\
20&33&2&0&0&3\\
21&37&9&0&0&3\\
22&40&2&0&0&3\\
23&44&2&0&0&3\\
24&48&13&0&0&3\\
25&52&4&0&0&3\\
26&56&3&0&0&3\\
27&61&18&0&0&3\\
28&65&5&0&0&3\\
29&70&5&0&0&3\\
30&75&23&0&0&3\\
31&80&6&0&0&3\\
32&85&8&0&0&3\\
33&91&29&0&0&3\\
34&96&8&0&0&3\\
35&102&10&0&0&3\\
36&108&38&0&0&3\\
37&114&10&0&0&3\\
38&120&11&0&0&3\\
\bottomrule\end{tabular}\end{center}
\lead{A witness at order 3.} At $n=12$ the profiles $(2,5,5)$ and $(3,3,6)$ agree through order 2. Their next counts are 20 and 22.
\clearpage\subsection*{4 blocks}
The three middle counts refer to unordered pairs of different profiles still indistinguishable after the indicated subset orders. The last column is the minimum sufficient order.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$n$&profiles&$C_2$&$C_3$&$C_4$&$D$\\\midrule
12&15&1&0&0&3\\
13&18&3&0&0&3\\
14&23&7&0&0&3\\
15&27&3&0&0&3\\
16&34&9&0&0&3\\
17&39&9&0&0&3\\
18&47&19&1&0&4\\
19&54&17&0&0&3\\
20&64&22&0&0&3\\
21&72&21&0&0&3\\
22&84&50&1&0&4\\
23&94&37&0&0&3\\
24&108&50&1&0&4\\
25&120&51&0&0&3\\
26&136&94&2&0&4\\
27&150&69&0&0&3\\
28&169&114&1&0&4\\
29&185&96&0&0&3\\
30&206&161&3&0&4\\
31&225&138&0&0&3\\
32&249&187&2&0&4\\
33&270&165&0&0&3\\
34&297&300&4&0&4\\
35&321&217&0&0&3\\
36&351&304&3&0&4\\
37&378&292&0&0&3\\
38&411&460&6&0&4\\
\bottomrule\end{tabular}\end{center}
\lead{A witness at order 4.} At $n=18$ the profiles $(1,4,5,8)$ and $(2,2,7,7)$ agree through order 3. Their next counts are 76 and 70.
\clearpage\subsection*{5 blocks}
The three middle counts refer to unordered pairs of different profiles still indistinguishable after the indicated subset orders. The last column is the minimum sufficient order.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$n$&profiles&$C_2$&$C_3$&$C_4$&$D$\\\midrule
12&13&2&0&0&3\\
13&18&3&0&0&3\\
14&23&6&0&0&3\\
15&30&10&0&0&3\\
16&37&13&0&0&3\\
17&47&20&0&0&3\\
18&57&26&0&0&3\\
19&70&43&1&0&4\\
20&84&56&1&0&4\\
21&101&71&1&0&4\\
22&119&87&1&0&4\\
23&141&131&2&0&4\\
24&164&157&2&0&4\\
25&192&206&3&0&4\\
26&221&240&3&0&4\\
27&255&321&5&0&4\\
28&291&378&5&0&4\\
29&333&479&6&0&4\\
30&377&573&6&0&4\\
31&427&722&9&0&4\\
32&480&827&10&0&4\\
33&540&994&11&0&4\\
34&603&1139&11&0&4\\
35&674&1506&15&0&4\\
36&748&1633&16&0&4\\
37&831&1953&19&0&4\\
38&918&2196&20&0&4\\
\bottomrule\end{tabular}\end{center}
\lead{A witness at order 4.} At $n=19$ the profiles $(1,1,4,5,8)$ and $(1,2,2,7,7)$ agree through order 3. Their next counts are 76 and 70.
\clearpage\subsection*{6 blocks}
The three middle counts refer to unordered pairs of different profiles still indistinguishable after the indicated subset orders. The last column is the minimum sufficient order.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$n$&profiles&$C_2$&$C_3$&$C_4$&$D$\\\midrule
12&11&2&0&0&3\\
13&14&2&0&0&3\\
14&20&4&0&0&3\\
15&26&9&0&0&3\\
16&35&14&0&0&3\\
17&44&19&0&0&3\\
18&58&38&0&0&3\\
19&71&45&0&0&3\\
20&90&73&1&0&4\\
21&110&109&2&0&4\\
22&136&143&2&0&4\\
23&163&185&2&0&4\\
24&199&294&5&0&4\\
25&235&348&4&0&4\\
26&282&482&7&0&4\\
27&331&645&8&0&4\\
28&391&824&12&0&4\\
29&454&1015&12&0&4\\
30&532&1403&21&0&4\\
31&612&1645&18&0&4\\
32&709&2165&27&0&4\\
33&811&2716&33&0&4\\
34&931&3288&39&0&4\\
35&1057&3936&41&0&4\\
36&1206&5252&61&1&5\\
37&1360&5984&58&0&4\\
38&1540&7367&76&0&4\\
\bottomrule\end{tabular}\end{center}
\lead{A witness at order 5.} At $n=36$ the profiles $(1,5,5,5,10,10)$ and $(2,2,7,7,7,11)$ agree through order 4. Their next counts are 507 and 525.
\clearpage\subsection*{7 blocks}
The three middle counts refer to unordered pairs of different profiles still indistinguishable after the indicated subset orders. The last column is the minimum sufficient order.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$n$&profiles&$C_2$&$C_3$&$C_4$&$D$\\\midrule
12&7&0&0&0&2\\
13&11&2&0&0&3\\
14&15&2&0&0&3\\
15&21&4&0&0&3\\
16&28&10&0&0&3\\
17&38&17&0&0&3\\
18&49&25&0&0&3\\
19&65&47&0&0&3\\
20&82&67&0&0&3\\
21&105&103&1&0&4\\
22&131&156&2&0&4\\
23&164&224&3&0&4\\
24&201&306&4&0&4\\
25&248&467&7&0&4\\
26&300&618&8&0&4\\
27&364&855&12&0&4\\
28&436&1165&15&0&4\\
29&522&1581&22&0&4\\
30&618&2044&25&0&4\\
31&733&2788&36&0&4\\
32&860&3546&43&0&4\\
33&1009&4658&56&0&4\\
34&1175&6026&69&0&4\\
35&1367&7699&88&1&5\\
36&1579&9595&103&0&4\\
37&1824&12482&137&1&5\\
38&2093&15453&157&1&5\\
\bottomrule\end{tabular}\end{center}
\lead{A witness at order 5.} At $n=35$ the profiles $(1,3,3,4,8,8,8)$ and $(2,2,2,6,7,7,9)$ agree through order 4. Their next counts are 168 and 174.
\clearpage\subsection*{8 blocks}
The three middle counts refer to unordered pairs of different profiles still indistinguishable after the indicated subset orders. The last column is the minimum sufficient order.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$n$&profiles&$C_2$&$C_3$&$C_4$&$D$\\\midrule
12&5&0&0&0&2\\
13&7&0&0&0&2\\
14&11&2&0&0&3\\
15&15&2&0&0&3\\
16&22&4&0&0&3\\
17&29&10&0&0&3\\
18&40&18&0&0&3\\
19&52&28&0&0&3\\
20&70&55&0&0&3\\
21&89&79&0&0&3\\
22&116&129&1&0&4\\
23&146&195&2&0&4\\
24&186&294&5&0&4\\
25&230&416&5&0&4\\
26&288&634&9&0&4\\
27&352&873&11&0&4\\
28&434&1275&17&0&4\\
29&525&1737&22&0&4\\
30&638&2417&34&0&4\\
31&764&3262&40&0&4\\
32&919&4548&61&0&4\\
33&1090&5944&69&0&4\\
34&1297&8004&96&0&4\\
35&1527&10538&118&0&4\\
36&1801&14030&157&1&5\\
37&2104&17945&188&1&5\\
38&2462&23589&250&2&5\\
\bottomrule\end{tabular}\end{center}
\lead{A witness at order 5.} At $n=36$ the profiles $(1,1,3,3,4,8,8,8)$ and $(1,2,2,2,6,7,7,9)$ agree through order 4. Their next counts are 168 and 174.
\clearpage\subsection*{9 blocks}
The three middle counts refer to unordered pairs of different profiles still indistinguishable after the indicated subset orders. The last column is the minimum sufficient order.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$n$&profiles&$C_2$&$C_3$&$C_4$&$D$\\\midrule
12&3&0&0&0&2\\
13&5&0&0&0&2\\
14&7&0&0&0&2\\
15&11&2&0&0&3\\
16&15&2&0&0&3\\
17&22&4&0&0&3\\
18&30&10&0&0&3\\
19&41&18&0&0&3\\
20&54&29&0&0&3\\
21&73&59&0&0&3\\
22&94&87&0&0&3\\
23&123&144&1&0&4\\
24&157&229&2&0&4\\
25&201&341&5&0&4\\
26&252&501&7&0&4\\
27&318&787&12&0&4\\
28&393&1095&15&0&4\\
29&488&1613&22&0&4\\
30&598&2317&30&0&4\\
31&732&3222&44&0&4\\
32&887&4452&56&0&4\\
33&1076&6364&85&0&4\\
34&1291&8517&104&0&4\\
35&1549&11645&139&0&4\\
36&1845&15836&181&0&4\\
37&2194&21185&237&1&5\\
38&2592&28008&296&1&5\\
\bottomrule\end{tabular}\end{center}
\lead{A witness at order 5.} At $n=37$ the profiles $(1,1,1,3,3,4,8,8,8)$ and $(1,1,2,2,2,6,7,7,9)$ agree through order 4. Their next counts are 168 and 174.
\clearpage\subsection*{10 blocks}
The three middle counts refer to unordered pairs of different profiles still indistinguishable after the indicated subset orders. The last column is the minimum sufficient order.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrr}\toprule
$n$&profiles&$C_2$&$C_3$&$C_4$&$D$\\\midrule
12&2&0&0&0&2\\
13&3&0&0&0&2\\
14&5&0&0&0&2\\
15&7&0&0&0&2\\
16&11&2&0&0&3\\
17&15&2&0&0&3\\
18&22&4&0&0&3\\
19&30&10&0&0&3\\
20&42&18&0&0&3\\
21&55&29&0&0&3\\
22&75&60&0&0&3\\
23&97&91&0&0&3\\
24&128&154&1&0&4\\
25&164&247&2&0&4\\
26&212&380&5&0&4\\
27&267&562&7&0&4\\
28&340&895&14&0&4\\
29&423&1279&18&0&4\\
30&530&1902&28&0&4\\
31&653&2760&37&0&4\\
32&807&3962&56&0&4\\
33&984&5532&71&0&4\\
34&1204&7972&108&0&4\\
35&1455&10960&138&0&4\\
36&1761&15236&190&0&4\\
37&2112&20949&242&0&4\\
38&2534&28660&329&1&5\\
\bottomrule\end{tabular}\end{center}
\lead{A witness at order 5.} At $n=38$ the profiles $(1,1,1,1,3,3,4,8,8,8)$ and $(1,1,1,2,2,2,6,7,7,9)$ agree through order 4. Their next counts are 168 and 174.

\end{document}